\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Adversarial prediction with label quotas]{Randomization gaps for adversarial list classification with overlapping label quotas}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\hypersetup{pdftitle={Randomization gaps for adversarial list classification with overlapping label quotas},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
For $C$ classes, a randomized list of size $k$ and a deterministic list of size $L\ge k$, we compute the sharp universal factor relating optimal adversarial errors. A polynomial size flow program gives both sides within a factor $1+k/N$ at resolution $N$. Finite attack systems witness the lower bound. The upper bound rounds any randomized predictor by thresholds drawn once per label. We recover the known single-prediction formula and obtain a closed formula for deterministic lists omitting one label. For equal list sizes the program computes the worst fractional cover gap for colored uniform hypergraphs to arbitrary relative accuracy. For arbitrary overlapping label quotas we give a second game without permutation symmetry. It yields a fully polynomial relative approximation scheme when the label--quota incidence graph has bounded treewidth, even for quotas of unbounded size.
\end{abstract}
\maketitle

\section{The price of a deterministic prediction}
A finite set of examples $i$ has masses $w_i\ge0$ summing to one, labels $y_i\in[C]$ and nonempty finite sets $Z_i$ of possible attacked observations. A predictor returns at each observation a random subset of at most $k$ labels. The adversary knows the rule and chooses the observation before the draw. Define
\[
 q_i=\max_{z\in Z_i}\PP\{y_i\text{ is absent at }z\}.
\]
Let $R_k$ be the minimum of $\sum_i w_i q_i$ and $D_L$ the deterministic minimum with lists of size at most $L$. Our object is
\[
 \Gamma(C,k,L)=\sup_{R_k>0} D_L/R_k,\qquad 1\le k\le L<C ,
\]
over all such systems. Put $r=L+1$, $d=r-k$. The formulation includes repetitions of a label with different neighborhoods and costs.

For single predictions, the connection with packing is studied in \cite{FMS,Dai,G}. Multimarginal transport gives algorithms for instance-specific robust risks \cite{T}. Our problem compares the two optima uniformly over instances, with resource augmentation allowed. For $k=L$, the covering problem has edges of size $r$ meeting $r$ distinct parts of a prescribed $C$-partition. When $C=r$ the gap $r/2$ is classical \cite{AHK}. The program below treats arbitrary $C$ and different list sizes.

\section{A finite game}
Fix an integer $N\ge1$. Let $\mathcal H_N$ consist of the decreasing integer vectors
\[
 N\ge h_1\ge\cdots\ge h_C\ge0,\qquad \sum_{a=1}^r h_a\le Nd-1 .
\]
Use the linear program
\begin{equation}\label{game}
 g_N=\min_{\mu\in\mathcal P(\mathcal H_N)}
       \max_{1\le j\le N}
       \frac{N}{Cj}\E_\mu\#\{a:h_a<j\}.
\end{equation}
Here $\mathcal P$ denotes probability laws on the indicated finite set.

\begin{theorem}\label{main}
For all parameters,
\[
             g_N\le\Gamma(C,k,L)\le(1+k/N)g_N.
\]
There is a flow formulation with $O(N^2 C^2 d)$ arcs. The upper bound applies to the risk of any given randomized rule. The lower bound uses at most $C(N+1)$ examples.
\end{theorem}

For proposed miss bounds $q_i\in[0,1]$, assign to label $a$ at $z$ the largest $1-q_i$ over examples of that label reaching $z$, or zero for an empty set. The demands are feasible precisely when their sum at each observation is at most $k$. Indeed the unit box with coordinate sum at most $k$ is the convex hull of indicator vectors of allowed lists. An extreme point cannot have two fractional coordinates by a transfer, or one by integrality of $k$. In particular, for any $r$ examples of distinct labels meeting at one observation,
\begin{equation}\label{necessary}
                        \sum q_i\ge d .
\end{equation}

\begin{proof}[Upper bound in Theorem~\ref{main}]
Draw $h$ according to an optimizer and permute its coordinates uniformly among the labels. Put $\lambda=1+k/N$. For a label $a$ with $h_a=N$ mark all its examples. Otherwise mark example $i$ of that label when $q_i<(h_a+1)/(N\lambda)$. At each observation give all labels of marked examples reaching it.

If $r$ distinct labels appeared together, take one marked representative of each and suppose $b$ of the $r$ coordinates equal $N$. Then $b\le d-1$ and the sum of the miss bounds is strictly below
\[
 b+\frac{N(d-b)-1+r-b}{N\lambda}\le d,
\]
since $(r-b-1)/(d-b)=1+(k-1)/(d-b)\le k$. This contradicts \eqref{necessary}. Every draw gives a deterministic predictor with lists of size at most $L$.

An example is unmarked precisely when its coordinate lies below $j=\min(N,\lfloor N\lambda q_i\rfloor)$. For $j=0$ this never happens. Otherwise \eqref{game} bounds its probability by $g_N j/N\le\lambda g_Nq_i$. Sum with weights and choose a realization with cost at most the average.
\end{proof}

\begin{proof}[Lower bound]
Make an example $(a,j)$ of each label at every level $0\le j\le N$ with proposed miss $j/N$. For each selection of $r$ examples with distinct labels and total level at least $Nd$, create one observation reached only by those examples. Also give each example a private observation. At a common observation the sum of demands is at most $r-d=k$, so these risks are feasible.

In the dual game of \eqref{game}, take an optimal distribution $\pi_j$ on the positive levels. Use unnormalized weights $\pi_j N/(Cj)$ per example on level $j$. The randomized cost is at most one. Give each level-zero example a weight exceeding the sum of all positive-level weights. An optimal deterministic rule protects all zero examples since protecting just those is feasible. For each label take the greatest level protected on every attack of that example. The resulting vector, after sorting, lies in $\mathcal H_N$ by the common observations. The cost of all higher levels is at least $g_N$ by finite minimax duality. Normalize the weights. The randomized optimum is positive since $g_N>0$ by the constraint at $N$ and a zero-error randomized rule would protect all positive-mass examples deterministically.
\end{proof}

\begin{proof}[Flow formulation]
Process levels $j=N,\ldots,0$ in descending order. A state records the number $a$ of entries already assigned and the sum $s$ contributed by the first $r$ positions. Assign $b$ of the remaining entries level $j$. The next state is
\[
       (a+b,s+j\min\{b,(r-a)_+\})
\]
and is retained if its second coordinate is below $Nd$. At level zero assign all remaining entries. A unit flow from the empty state to completion decomposes into a mixture of sorted vectors. The expected count at level $j$ is the total flow on that layer weighted by $b$. Cumulative sums give all constraints of \eqref{game}. There are at most $(N+1)(C+1)Nd$ states and at most $C+1$ choices at each.
\end{proof}

The flow also gives an efficient deterministic rounding. Decompose it by repeatedly extracting a path and subtracting the smallest flow on that path. At most one path per arc is needed. For each resulting vector solve the assignment problem between the labels and its entries, charging the total weight of unmarked examples of that label. A minimum cost assignment is no worse than a random permutation in expectation. Return the best of these assignments.

\section{Closed formulas}

The single-prediction formula below recovers Singh's vertex-cover integrality gap \cite[Theorem~2.1]{Singh}: by Corollary~\ref{cover} the graph is $C$-colorable, so its fractional chromatic number is at most $C$, and the complete graph attains the resulting bound. We include the threshold construction alongside the list-size formulas.

\begin{theorem}\label{closed}
For single predictions $\Gamma(C,1,1)=2-2/C$. For $L=C-1$,
\[
 \Gamma(C,k,C-1)=
 \begin{cases}
  2k/C,&2k\le C,\\
  C/(2(C-k)),&2k\ge C .
 \end{cases}
\]
For fixed $k,L$ one has $\Gamma(C,k,L)\to r/d$ as $C\to\infty$.
\end{theorem}
\begin{proof}
For single predictions draw $U$ uniformly on $[0,1/2]$. Use thresholds $U$ for every label except one uniformly selected label with threshold $1-U$. Mark if $q_i$ is strictly below its threshold. Every pair sums to at most one and each marginal distribution function is bounded by $(2-2/C)x$ at $x\in[0,1]$. The complete graph of pair conflicts with equal weights has randomized cost $1/2$ and deterministic cost $1-1/C$ \cite[cf.~Theorem~2.1]{Singh}. More generally one example per label with equal weights and all $r$-wise conflicts has randomized cost $d/r$ by averaging, and deterministic cost $1-(r-1)/C$. The constant threshold $d/r$ gives the matching limiting upper bound.

For $C=r$, a uniform random permutation of the coordinates under an optimal law in \eqref{game} gives a common marginal $H$. Thus
\[
 \frac dC\ge\E(H/N)\ge\frac1N\sum_{j=1}^N(1-g_N j/N)_+ .
\]
Since $g_N$ tends to the sharp factor, integration gives $d/C\ge1-\Gamma/2$ if $\Gamma\le1$, and $d/C\ge1/(2\Gamma)$ otherwise. This proves the lower bounds.

For the upper bounds we need $m\ge2$ uniform variables on $[0,1]$ with sum $m/2$. Use complementary pairs and, for odd $m$, a randomly permuted triple $(U,U+1/2,1-2U)$ with $U$ uniform on $[0,1/2]$. If $2k\ge C$, use $C$ such variables scaled by $2d/C$. Their thresholds sum to $d$, so strict marking works. Each miss probability is at most $Cq_i/(2d)$. If $2k<C$, choose $2k$ labels uniformly without replacement and use unscaled variables there. Protect all other labels unconditionally. Any violating selection would involve every label with total miss strictly below $k+C-2k=d$. The probability of being left out is at most $2kq_i/C$.
\end{proof}

\section{A covering interpretation}
\begin{corollary}\label{cover}
For $k=L$, $\Gamma(C,k,k)$ equals the worst ratio of integral to fractional weighted vertex cover numbers in $(k+1)$-uniform hypergraphs equipped with a coloring by $C$ colors in which no edge repeats a color.
\end{corollary}
\begin{proof}
Make one vertex per example, with a hyperedge for each $k+1$ distinct labels meeting at one observation, choosing one example per label. By \eqref{necessary} the miss probabilities form a fractional cover. A deterministic predictor can protect the complement of any integral cover. Conversely realize each hyperedge as its own observation, adding private observations. Then fractional covers in the unit cube are feasible miss bounds by the demand criterion, and every deterministic error set covers every edge.
\end{proof}

\section{Overlapping quotas and tractable rounding}

A deterministic output may face a total size limit, category caps and limits on overlapping sets of labels. Keep the randomized list size $k$. Prescribe a nonempty collection $\mathcal Q$ of sets $U$ of labels with integral limits $k\le L_U<|U|$. Require the deterministic list $S$ at every observation to obey $|S\cap U|\le L_U$ simultaneously. Let $\Gamma_{\mathcal Q}$ be the worst ratio as before. Use $r_U=L_U+1$. On vectors $h\in\{0,\ldots,N\}^C$ impose
\[
 \sum_{a\in A}h_a\le N(r_U-k)-1
 \quad(U\in\mathcal Q,\ A\subseteq U,\ |A|=r_U).
\]
Minimize over distributions on these vectors the quantity
\[
 v_N=\min_\mu\max_{a,\ 1\le j\le N}
          (N/j)\PP_\mu(h_a<j).
\]
No permutation of the coordinates is made.

\begin{theorem}\label{quotas}
One has $v_N\le\Gamma_{\mathcal Q}\le(1+k/N)v_N$. The lower bound uses $C(N+1)$ examples. Given a tree decomposition of width $w$ with $b$ bags for the bipartite incidence graph of labels and quotas, the game admits a linear program of size
\[
 (b+C+|\mathcal Q|)(CN+1)^{O(w+1)} .
\]
For bounded $w$ this gives a fully polynomial relative approximation scheme and a deterministic rounding algorithm. Quota cardinalities are unrestricted.
\end{theorem}
\begin{proof}
Use the marking rule of Theorem~\ref{main} with each coordinate in its own position. A violating quota would contradict the marking calculation there with $r=r_U$ and $d=r_U-k$. A label $a$ at miss level $q$ has probability at most $(1+k/N)v_N q$ of being unmarked. For the converse create the same layered examples. Introduce a common observation for each choice of $r_U$ distinct labels in $U$ and levels whose sum is at least $N(r_U-k)$, for every $U$. This still permits the randomized demands at every observation. For a dual distribution $\pi_{aj}$ use weights $\pi_{aj}N/j$ on positive levels and dominant weights at zero as before. The greatest protected levels have to satisfy every displayed quota test. Their dual loss is at least $v_N$, while the randomized construction costs at most one before normalization. Since no vector can have every coordinate $N$, $v_N>0$. Zero randomized risk would also permit zero deterministic risk, as every list of size at most $k$ obeys the quotas.

For the size bound the sum of the $r_U$ largest levels in $U$ equals
\[
 \min_{0\le z\le N,\ z\in\mathbb Z}
 \left\{r_U z+\sum_{a\in U}(h_a-z)_+\right\}.
\]
Indeed every term in braces dominates that sum, and the $r_U$th largest level gives equality. Guess one minimizing pivot, or any feasible pivot, per quota. On a decomposition of the incidence graph, use label values $h_a$ and quota pivots $z_U$ on the bags in which they appear. Each incidence edge is assigned to one bag containing both ends. Root the decomposition and split high-degree branching by copies of a bag to obtain at most two children with $O(b)$ bags. For every quota present in a bag store a partial sum between zero and $CN$. Require it to be the sum of the local assigned excesses $(h_a-z_U)_+$ and the partial sums of its children containing that quota. At its highest bag enforce the full inequality after adding $r_U z_U$. Require label and pivot agreement on intersections. Connectedness of bags for each vertex proves that accepting configurations project precisely to the feasible vectors.

For clarity, turn the computation into a linear program by keeping a probability for each allowed transition consisting of one bag state and its child states. Normalize each table, and equate the child-state marginal with the corresponding marginal in its parent's table. These tables glue into a distribution by sampling downwards conditional on each state of positive probability. Conversely any distribution gives feasible tables. Read each label marginal at one bag containing it and impose the objective inequalities there. Each state has at most $(N+1)^{w+1}(CN+1)^{w+1}$ possibilities and each transition involves at most three states. This proves the size bound. The gluing step is related to bounded-treewidth formulations for constraint satisfaction \cite{KK}. Using the incidence graph here allows a single quota to touch all labels at width one.

Take $N=\lceil k/\epsilon\rceil$ for relative tolerance $\epsilon>0$. All coefficients have polynomial bit size. To round deterministically, choose at the root a positive transition minimizing conditional expected unmarked weight. Continue with each child, charging each label's unmarked weight at its highest bag alone. Conditional expectations are obtained by the same tree recursion, and the final weight cannot exceed the initial expectation. The companion includes a small-instance solver by direct enumeration for comparing quota systems.
\end{proof}

\end{document}